\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.88in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Upward planar digraphs have unbounded page number},
  pdfauthor={Peter Graham}
}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\title{Upward planar digraphs have unbounded page number}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that for every positive integer $p$ there is a finite upward planar
digraph that has no book embedding with $p$ pages in which every arc points
forward along the spine. This answers in the negative
the question whether upward planar digraphs have bounded page number, which
goes back to Nowakowski and Parker, who asked it for planar posets. The
narrower question for planar posets, whose digraphs have no transitive arcs, is not
settled here. The proof adapts an induction that Jungeblut, Merker and Ueckerdt used
for acyclic digraphs of treewidth two. The new ingredient is a gadget that
contains three copies of the digraph from the previous step. The theorem,
including the existence of the upward planar drawings, is proved in the proof
assistant Lean.

This work has not yet been reviewed by experts. The proofs, the Lean
formalization, the figure and the text were produced by AI models from OpenAI
and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}

A book embedding of a graph places its vertices on a line, the spine, and its
edges on pages, which are half-planes bounded by the spine, so that no two edges
on the same page cross. Yannakakis~\cite{yannakakis} proved that every planar
graph has a book embedding with four pages. For an acyclic digraph one also
requires that every arc points forward along the spine. Then no fixed number of
pages is enough for all planar acyclic digraphs, by an example
of Heath, Pemmaraju and Trenk~\cite[Section~5]{hpt}; see
also~\cite[Section~1]{jmu25}. We show that this remains true for those that
can be drawn without crossings and with every arc pointing upward.

An \emph{upward planar} digraph is one that can be drawn in the plane without
crossings so that every arc is a curve with strictly increasing
$y$-coordinate that contains no vertices besides its ends. A \emph{$p$-page book embedding} of an acyclic digraph
consists of a topological order $<$ of its vertices, that is, a linear order
with $u<v$ for every arc $uv$, called the \emph{spine order}, and an assignment of its arcs to $p$ pages such that no two arcs $uv$ and $wz$
with $u<w<v<z$ are on the same page. Two such arcs are said to \emph{cross}.
The least possible $p$ is the \emph{page number}, also called stack number or
book thickness. Our main result is the following.

\begin{theorem}\label{thm:main}
For every integer $p\ge 1$ there is a finite upward planar digraph that has no
$p$-page book embedding.
\end{theorem}

The question whether upward planar digraphs have bounded page number is stated as
open in~\cite[Open Problem~1.2]{jmu25} and~\cite[Open Problem~1]{noepup}.
Nowakowski and Parker~\cite[Section~5, Problem~1]{np} asked it for planar posets,
that is, for upward planar digraphs without transitive arcs~\cite{jmu23}. An arc
$uv$ is transitive if there is another directed path from $u$ to $v$. The question
for all upward planar digraphs is credited to them in~\cite{jmu25}, and to Heath and
Pemmaraju~\cite{hp} and Heath, Pemmaraju and Trenk~\cite{hpt} in~\cite{ffr,noepup}.

Planar acyclic digraphs that are not upward planar can have page number linear in
the number of vertices, as the example above shows~\cite[Section~1]{jmu25}.
The page number of a poset is that of its Hasse diagram, viewed as an acyclic
digraph. Heath and Pemmaraju~\cite{hp97} showed that it can be linear in the number
of elements even if the diagram is planar as an undirected graph, a condition that,
unlike upward planarity, ignores the directions of the arcs.
Upward planar $3$-trees have bounded page number by a theorem of Frati, Fulek and
Ruiz-Vargas~\cite[Corollary~2]{ffr}, and so do outerplanar acyclic digraphs, as
Heath, Pemmaraju and Trenk had conjectured~\cite[Conjecture~1]{hpt}, by a theorem
of Jungeblut, Merker and Ueckerdt~\cite[Theorem~1.3]{jmu25}. For all
upward planar digraphs on $n$ vertices, the same authors proved the upper bound
$O((n\log n)^{2/3})$~\cite{jmu23}. The best lower bound given
in~\cite{jmu23,noepup} is five pages.

Theorem~\ref{thm:main} does not settle the question for planar posets, where
transitive arcs are not allowed; see the end of Section~\ref{sec:construction}.
That question is stated as open in~\cite{jmu23,jmu25}. Nor does the theorem settle
whether upward planar $2$-trees have bounded page number, which is stated as open
in~\cite[Open Problem~5.2]{jmu25}.

Jungeblut, Merker and Ueckerdt~\cite[Theorem~1.4]{jmu25} showed that acyclic
digraphs of treewidth two have unbounded page number. They say that the family
they construct for this is not upward planar~\cite[Section~5]{jmu25}. Pairwise
crossing arcs need different pages, and their induction enlarges a set of
pairwise crossing arcs one arc at a time. At each step there are also many nested
arcs, all of which cross every arc of the set. Between the ends of the outermost
of them they find a further arc for the set and a new family of nested arcs that
all cross this arc and the arcs already in the set. We follow this induction.
What is new is the gadget of Section~\ref{sec:construction}, which contains three
copies of the digraph from the previous step.

\section{Sweeps}

We build digraphs by moving a directed path from left to right across the
drawing.

\begin{definition}\label{def:sweep}
A \emph{sweep} from a directed path $P$ to a directed path $P'$ is a sequence
of directed paths $P=P_0,P_1,\dots,P_r=P'$ in which each $P_i$ arises from
$P_{i-1}$ by replacing a subpath, from a vertex $c$ to a vertex $d\ne c$, by
another directed path from $c$ to $d$ whose interior vertices do not occur in
$P_0,\dots,P_{i-1}$. The \emph{digraph of the sweep} consists of all vertices
and arcs of $P_0,\dots,P_r$.
\end{definition}

\begin{lemma}\label{lem:sweep}
The digraph of a sweep is upward planar.
\end{lemma}

\begin{proof}
Draw $P_0$ upward on a vertical line. Suppose that $P_0,\dots,P_{i-1}$ have
been drawn so that $P_{i-1}$ is the graph $x=f(y)$ of a continuous function
and nothing lies to the right of it. If the replaced subpath runs from
height $s$ to height $t$, draw the new one on the curve
$x=f(y)+(y-s)(t-y)$, $s\le y\le t$, with its interior vertices at distinct
increasing heights strictly between $s$ and $t$. This curve meets the earlier
drawing only in its endpoints, and $P_i$ again bounds the drawing on the
right. Finally delete all but one of any parallel arcs.
\end{proof}

\section{The construction}\label{sec:construction}

In outline, we construct digraphs $D_0,D_1,\dots$ one after the other, and each
step adds a page to the lower bound. Every $D_k$ has a long directed path. In
$D_{k+1}$ this path passes through the ends of many nested arcs, which come in
pairs $A_iB_i$, $a_ib_i$, and between the two arcs of each pair we place a
gadget. The gadget contains three copies of $D_k$ and the directed paths
$A\to x\to B$, $d_\ell\to u\to x$ and $x\to v\to h_1$, shown in
Figure~\ref{fig:gadget}. If there are enough gadgets, then in every $p$-page book
embedding two of them have the same pages on these paths and have their vertices
$x$ on the same side of the middle of the long path of $D_{k+1}$. This restricts the
positions of the middle vertices $x$, $u$ and $v$, and four alternatives remain.
In each of them, one of the two gadgets contains a copy of $D_k$ whose long path
has its first half before the middle of the long path of $D_{k+1}$ and its second
half after it. Moreover, an arc of that gadget crosses every arc of the copy that
leads from the part of the spine between the ends of the first half to the part
between the ends of the second. So this arc needs a further page.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.8cm,y=0.8cm,
  every node/.style={font=\small},
  thinarc/.style={line width=0.4pt},
  key/.style={line width=1.1pt}]
\newcommand{\up}[3][]{\draw[#1] (#2,0) arc[start angle=180,end angle=0,x radius={(#3-#2)/2},y radius={(#3-#2)*0.21}];}
\newcommand{\dn}[3][]{\draw[#1] (#2,0) arc[start angle=180,end angle=360,x radius={(#3-#2)/2},y radius={(#3-#2)*0.21}];}
\fill[gray!28] (4,0) arc[start angle=180,end angle=0,x radius=5,y radius=2.1] -- (13,0)
  arc[start angle=0,end angle=180,x radius=4,y radius=1.68] -- cycle;
\fill[gray!28] (1,0) arc[start angle=180,end angle=360,x radius=3.5,y radius=1.47] -- (7,0)
  arc[start angle=360,end angle=180,x radius=2.5,y radius=1.05] -- cycle;
\fill[gray!28] (10,0) arc[start angle=180,end angle=360,x radius=3.5,y radius=1.47] -- (16,0)
  arc[start angle=360,end angle=180,x radius=2.5,y radius=1.05] -- cycle;
\up[thinarc]{4}{14}\up[thinarc]{5}{13}
\dn[thinarc]{1}{8}\dn[thinarc]{2}{7}
\dn[thinarc]{10}{17}\dn[thinarc]{11}{16}
\up[key]{3}{15}
\up[thinarc]{0}{3}\up[thinarc]{15}{18}
\up[key]{6}{9}\up[key]{9}{12}
\dn[thinarc]{0}{18}
\dn[key]{0}{9}\dn[key]{9}{18}
\draw[key] (2,0) arc[start angle=180,end angle=360,x radius=2,y radius=0.68];
\draw[key] (12,0) arc[start angle=180,end angle=360,x radius=2,y radius=0.68];
\draw[thinarc] (0,0) -- (18,0);
\foreach \i in {0,...,18} \fill (\i,0) circle (1.6pt);
\node[left] at (0,0) {$A$};
\node[right] at (18,0) {$B$};
\node[below right,inner sep=2pt] at (3,0) {$a$};
\node[below left,inner sep=2pt] at (15,0) {$b$};
\foreach \i/\t in {1/{d_1},2/{d_\ell},7/{w_1},8/{w_\ell},10/{z_1},11/{z_\ell},16/{h_1},17/{h_\ell}} \node[above] at (\i,0) {$\t$};
\foreach \i/\t in {4/{g_1},5/{g_\ell},13/{y_1},14/{y_\ell}} \node[below] at (\i,0) {$\t$};
\node at (6.3,-0.3) {$u$};
\node at (11.7,-0.3) {$v$};
\node at (9,0.5) {$x$};
\node at (9,1.88) {$D^2$};
\node at (4.5,-1.26) {$D^1$};
\node at (13.5,-1.26) {$D^3$};
\end{tikzpicture}
\caption{An upward planar drawing of the gadget, turned so that arcs point to
the right. The horizontal line is the path~\eqref{eq:order}, and its two sides do
not stand for pages. The shaded regions contain the copies of $D_k$. The thick arcs are $ab$ and the arcs of the paths $A\to x\to B$,
$d_\ell\to u\to x$ and $x\to v\to h_1$.}
\label{fig:gadget}
\end{figure}

Fix $p\ge1$ and put $m=3p^6+1$. We construct digraphs $D_0,D_1,\dots$, which
depend on $p$. Here $D_k$ is the digraph of a sweep from a directed path with an even number $2\ell_k$
of vertices, its \emph{long path}, to a single arc joining the ends of that
path. We call the first $\ell_k$ vertices of the long path its \emph{lower
half} and the last $\ell_k$ its \emph{upper half}.

The digraph $D_0$ consists of the long path $A\to S\to H\to B$ and the arc
$AB$. Suppose that $D_k$ has been constructed, and write $\ell=\ell_k$.

\paragraph{The gadget.}
We describe a sweep from a path $A\to a\to b\to B$ to the arc $AB$. It has four
steps. After the second step the current path is
\begin{equation}\label{eq:order}
A,\;d_1,\dots,d_\ell,\;a,\;g_1,\dots,g_\ell,\;u,\;w_1,\dots,w_\ell,\;x,\;
z_1,\dots,z_\ell,\;v,\;y_1,\dots,y_\ell,\;b,\;h_1,\dots,h_\ell,\;B,
\end{equation}
where all vertices other than $A,a,b,B$ are new. The gadget contains three
disjoint copies $D^1,D^2,D^3$ of $D_k$, with long paths
\[
d_1,\dots,d_\ell,w_1,\dots,w_\ell;\qquad
g_1,\dots,g_\ell,y_1,\dots,y_\ell;\qquad
z_1,\dots,z_\ell,h_1,\dots,h_\ell .
\]
See Figure~\ref{fig:gadget}. When the long path of $D^1$ or $D^3$ is a subpath
of the current path, we apply the sweep of that copy to this subpath and leave
the rest of the path unchanged. For $D^2$ we use the \emph{reversed sweep}, which
has the same paths in reverse order and leads from the arc $g_1y_\ell$ to the
long path of $D^2$. It is a sweep, because by Definition~\ref{def:sweep} a vertex
that leaves the path in the sweep of $D^2$ never returns, and it has the same
digraph. When we start with a copy, its vertices that are not on the current path
have not been used before, so the whole sequence is a sweep. The steps are as
follows.
\begin{enumerate}
\item Replace the arc $ab$ by $a\to g_1\to y_\ell\to b$. Apply the reversed
sweep of $D^2$ to the arc $g_1y_\ell$. Replace the arc $g_\ell y_1$ by
$g_\ell\to u\to x\to v\to y_1$.
\item Insert $d_1,\dots,d_\ell$ into the arc $Aa$, that is, replace the arc by the
path $A,d_1,\dots,d_\ell,a$. Then insert $w_1,\dots,w_\ell$ into
$ux$, then $z_1,\dots,z_\ell$ into $xv$, and $h_1,\dots,h_\ell$ into $bB$. The
path is now~\eqref{eq:order}.
\item Replace the subpath from $d_\ell$ to $u$ by the arc $d_\ell u$, and then
$d_\ell\to u\to w_1$ by $d_\ell w_1$. Replace the subpath from $v$ to $h_1$ by
the arc $vh_1$, and then $z_\ell\to v\to h_1$ by $z_\ell h_1$. The path is now
$A,d_1,\dots,d_\ell,w_1,\dots,w_\ell,x,z_1,\dots,z_\ell,h_1,\dots,h_\ell,B$ and
contains the long paths of $D^1$ and $D^3$.
\item Apply the sweeps of $D^1$ and $D^3$. The path is now
$A,d_1,w_\ell,x,z_1,h_\ell,B$. Replace the parts before and after $x$ by the
arcs $Ax$ and $xB$, and finally $A\to x\to B$ by $AB$.
\end{enumerate}

\paragraph{The digraph $D_{k+1}$.}
Take the directed path
\begin{equation}\label{eq:long}
A_1,a_1,A_2,a_2,\dots,A_m,a_m,\;A_{m+1},S,H,B_{m+1},\;b_m,B_m,\dots,b_2,B_2,b_1,B_1 .
\end{equation}
Replace $A_{m+1}\to S\to H\to B_{m+1}$ by the arc $A_{m+1}B_{m+1}$. Then, for $i=m,m-1,\dots,1$,
replace the path of length three from $a_i$ to $b_i$ by the arc $a_ib_i$, and
apply the gadget, with new vertices, to the subpath
$A_i\to a_i\to b_i\to B_i$ of the current path. This leaves the arc $A_iB_i$, and after the step
$i=1$ it leaves the arc $A_1B_1$. So $D_{k+1}$ is the digraph of a sweep
from~\eqref{eq:long} to $A_1B_1$, and $\ell_{k+1}=2m+2$. The lower half of its
long path ends with $S$, and the upper half begins with $H$. By
Lemma~\ref{lem:sweep}, every $D_k$ is upward planar.

Every $D_k$ contains a transitive arc, namely $AB$ in $D_0$ and $A_{m+1}B_{m+1}$ in
$D_{k+1}$. So these digraphs do not answer the question for planar posets.

\section{Proof of Theorem~\ref{thm:main}}

For a spine order and vertices $P\le Q$, let $[P,Q]$ be the set of vertices
$M$ with $P\le M\le Q$. We call $[P,Q]$ the \emph{span} of a path from $P$ to
$Q$. Theorem~\ref{thm:main} follows from the case $k=p$ of the following
statement: a $p$-page book embedding of $D_p$ would use at least $p+1$ pages, and
$D_p$ is upward planar by Lemma~\ref{lem:sweep}.

\begin{proposition}\label{prop:main}
Let $k\ge0$, let $A,\dots,S$ be the lower half and $H,\dots,B$ the upper half
of the long path of $D_k$. In every $p$-page book embedding of $D_k$, the arcs
with tail in $[A,S]$ and head in $[H,B]$ occupy at least $k+1$ pages.
\end{proposition}

We use the following observation about pairs of paths.

\begin{lemma}\label{lem:paths}
Let $P\to M\to Q$ and $P'\to M'\to Q'$ be directed paths in a digraph with a
book embedding, on six distinct vertices, with $P<P'$ and $Q'<Q$. If $PM$ and
$P'M'$ are on the same page and $MQ$ and $M'Q'$ are on the same page, then
$M<P'$ or $M>Q'$.
\end{lemma}

\begin{proof}
Suppose that $P'<M<Q'$. If $M<M'$, then $P<P'<M<M'$, so $PM$ and $P'M'$ cross.
If $M'<M$, then $M'<M<Q'<Q$, so $M'Q'$ and $MQ$ cross. Either way two crossing
arcs are on the same page.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:main}]
We use induction on $k$. For $k=0$ the arc $AB$ suffices. Assume the statement
for $k$ and consider a $p$-page book embedding of $D_{k+1}$, with the notation
of~\eqref{eq:long}, so that the ends of the long path are $A_1$ and $B_1$. Denote
the vertices of the $i$th gadget as in~\eqref{eq:order}, with $i$ as a further
index where needed. The vertices named in~\eqref{eq:order} are distinct, also for
different gadgets, so we can apply Lemma~\ref{lem:paths} to paths from two
gadgets. The spine order respects the paths~\eqref{eq:long}
and~\eqref{eq:order}.

There are at most $p^6$ possibilities for the pages of the six arcs
\[
Ax,\quad xB,\quad d_\ell u,\quad ux,\quad xv,\quad vh_1
\]
of a gadget. Since $m>3p^6$, some four gadgets agree in all six pages. Let
$i_1<i_2<i_3<i_4$ be their indices. For $i\in\{i_1,i_2,i_3\}$, apply
Lemma~\ref{lem:paths} to the paths $A\to x\to B$ of the gadgets $i$ and $i_4$.
It gives $x_i<A_{i_4}<S$ or $x_i>B_{i_4}>H$. Hence for two of the
three indices the vertices $x_i$ lie on the same side of $S$ and $H$. We
write the vertices of the gadget with the smaller of these two indices without
a prime and those of the other with a prime. Then
\begin{equation}\label{eq:nested}
A<d_\ell<a<A'<d'_\ell<a'<S<H<b'<h'_1<B'<b<h_1<B .
\end{equation}
Lemma~\ref{lem:paths}, applied to $A\to x\to B$ and $A'\to x'\to B'$, gives
$x<A'$ or $x>B'$.

Since $x$ and $x'$ lie on the same side of $S$ and $H$, there are two cases, each
with two alternatives. In each alternative we name a copy $D^j$ in the unprimed
gadget and an arc $e$, and we check two things:
\begin{itemize}
\item the lower half of the long path of $D^j$ lies below $S$ and the upper half
above $H$;
\item the arc $e$ crosses every arc of $D^j$ with tail in the span of the lower
half and head in the span of the upper half.
\end{itemize}
This suffices. The given embedding restricts to a $p$-page book embedding of
$D^j$, so by the induction hypothesis the arcs in the second item occupy at least
$k+1$ pages, and $e$ is on a further page. All these arcs, including $e$, have
tail in $[A_1,S]$ and head in $[H,B_1]$, which proves the statement for $k+1$.
Below, the tails and the heads are those of the arcs in the second item.

\smallskip
\emph{Case 1: $x<S$ and $x'<S$.} Then $x<A'<x'$. By~\eqref{eq:nested},
$h'_1<h_1$, so Lemma~\ref{lem:paths} applies to $x\to v\to h_1$ and
$x'\to v'\to h'_1$ and gives $v<x'$ or $v>h'_1$.
\begin{itemize}
\item If $v<x'$, take $D^3$ and $e=ab$. We have
$a<z_1<z_\ell<v<x'<S$ and $H<b<h_1<h_\ell<B$. So the tails lie between $a$ and
$b$ and the heads lie above $b$.
\item If $v>h'_1$, take $D^2$ and $e=xB$. We have
$a<g_1<g_\ell<x<S$ and $H<h'_1<v<y_1<y_\ell<b<B$. So the tails lie below $x$
and the heads lie between $x$ and $B$.
\end{itemize}

\emph{Case 2: $x>H$ and $x'>H$.} Then $x>B'>x'$. By~\eqref{eq:nested},
$d_\ell<d'_\ell$, so Lemma~\ref{lem:paths} applies to $d_\ell\to u\to x$ and
$d'_\ell\to u'\to x'$ and gives $u<d'_\ell$ or $u>x'$.
\begin{itemize}
\item If $u<d'_\ell$, take $D^2$ and $e=Ax$. We have
$A<g_1<g_\ell<u<d'_\ell<S$ and $H<x<y_1<y_\ell<B$. So the tails lie between
$A$ and $x$ and the heads lie above $x$.
\item If $u>x'$, take $D^1$ and $e=ab$. We have
$A<d_1<d_\ell<a<S$ and $H<x'<u<w_1<w_\ell<b$. So the tails lie below $a$ and
the heads lie between $a$ and $b$.\qedhere
\end{itemize}
\end{proof}

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} is proved in Lean~4 with the library
Mathlib~\cite{mathlib}. The formal theorem is as follows. The files abbreviate its
statement as \texttt{Statement}.
\begin{quote}\ttfamily\frenchspacing
theorem UpwardBooks.upwardPlanar\_pages\_unbounded :\\
\hspace*{1em}$\forall$ p : $\mathbb{N}$, $\exists$ (n : $\mathbb{N}$)
(G : Digraph (Fin n)),\\
\hspace*{2em}UpwardPlanar G $\wedge$ IsEmpty (UpwardBook G p)
\end{quote}
Here \texttt{G} is a digraph with vertex set $\{0,\dots,n-1\}$, given by its
adjacency relation, so there are no parallel arcs. \texttt{UpwardPlanar G} says
that \texttt{G} has a drawing of the following kind. The vertices are distinct
points of $\mathbb{R}^2$. Every arc $uv$ is a continuous curve from the point of
$u$ to the point of $v$ with strictly increasing second coordinate. A curve
contains no point of a vertex other than its ends, and the curves of different
arcs meet only in points of vertices. An element of \texttt{UpwardBook G p}
consists of distinct natural numbers as positions of the vertices, increasing
along every arc, and an assignment of the arcs to $p$ pages for which arcs $uv$
and $wz$ with $u<w<v<z$ are on different pages. \texttt{IsEmpty} says that there
is no such element. If \texttt{G} had a $p$-page
book embedding as defined in the introduction, then numbering its vertices in the
spine order would give such an element. For $p\ge1$ the formal statement therefore
gives Theorem~\ref{thm:main}. The comparison of these definitions with those in the
introduction, including the numbering just described, is not part of the Lean proof.
Neither is the remark on transitive arcs at the end of Section~\ref{sec:construction}.

Lemma~\ref{lem:sweep}, Proposition~\ref{prop:main} and Lemma~\ref{lem:paths}
are also stated and proved in Lean, in the namespace \texttt{UpwardBooks}:
\begin{center}
\begin{tabular}{ll}
Lemma~\ref{lem:sweep} & \texttt{sweepDigraph\_upwardPlanar}\\
Proposition~\ref{prop:main} & \texttt{D\_pages}\\
Lemma~\ref{lem:paths} & \texttt{paths\_of\_length\_two}
\end{tabular}
\end{center}
In \texttt{Paper.lean} a sweep is a sequence of lists of vertices, and $D_k$ is defined
by the steps of Section~\ref{sec:construction} in the same order. In a comment
there, $A_{m+1}$ and $B_{m+1}$ are called $C$ and $D$. The Lean proof of
Theorem~\ref{thm:main} uses an inductive description of the same construction, in
\texttt{Disks.lean} and \texttt{Sweeps.lean}, which completes the left side of each
gadget before the right. The theorems
\texttt{D\_upwardPlanar} and \texttt{D\_no\_book} say that $D_p$ itself is
upward planar and has no $p$-page book embedding. The four alternatives in
Cases 1 and 2 of the proof of Proposition~\ref{prop:main} are in the theorem
\texttt{Upward.force}. The proof of Theorem~\ref{thm:main} uses only Lean's
standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The Lean
files and instructions for checking them are at
\begin{center}\small
\url{https://github.com/6/clank-lab/tree/upward-planar-pages-v1/results/upward-planar-pages}
\end{center}

\end{document}